\documentclass[12pt,a4paper]{article}
\usepackage[textwidth=13.5cm,textheight=23.4cm,headheight=16pt,headsep=7mm,footskip=11mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{array,tabularx,booktabs,xcolor,fancyhdr,titlesec,enumitem}
\definecolor{navy}{HTML}{163957}
\definecolor{links}{HTML}{105A72}
\usepackage[unicode=true,colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Additive twists of a class number sign and prime clusters in short intervals},pdfauthor={Rui Hao},pdfsubject={Analytic number theory}}
\setlist{leftmargin=1.55em,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[1]
\titleformat{\section}{\normalfont\large\bfseries\color{navy}}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing{\section}{0pt}{2.0ex plus .9ex minus .4ex}{1.1ex}
\titlespacing{\subsection}{0pt}{1.6ex plus .5ex minus .3ex}{.6ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}
\newcommand{\one}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}
\newcommand{\U}{\mathcal U}
\newcommand{\PP}{\mathcal P}
\newcommand{\fa}{\mathfrak a}

\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fd}{\mathfrak d}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fg}{\mathfrak g}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\dist}{dist}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\av}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\begin{document}
\hyphenation{Radomskii blocks de-vel-op-ment}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
{\sffamily\footnotesize\color{links} PREPRINT\par}
\vspace{10pt}
{\fontsize{19}{23}\selectfont\bfseries\color{navy}
Additive twists of a class number sign\\
and prime clusters in short intervals\par}
\vspace{5pt}
{\large Rui Hao\par}
\end{center}
\vspace{2pt}
\begin{abstract}
For primes \(p\equiv-1\bmod 16\) the class number of
\(\Q(\sqrt{-8p})\) is divisible by \(8\). Give \(p\) sign \(+1\) if this
class number is divisible by \(16\), and sign \(-1\) otherwise. For fixed
\(0<\Delta\le 1/48\) and \(H=X^{13/16+\Delta}\), we prove a bound
\(O_{\Delta,\eps}(HX^{-\Delta^2/5+\eps})\) for the logarithmically
weighted sum of these signs on subintervals of \((X,X+H]\), uniformly
in a real additive twist. The proof averages a complete mixed moment
over an ideal residue ring. For factors of comparable norm, shifts
tangent to the norm curve permit one moment estimate across all
sectors. For each sign and every sufficiently large \(X\), the interval
\((X,X+H]\) contains
\(H^{1-o(1)}\) disjoint intervals of length at most \((\log X)^{1/3}\)
with \(\gg_\Delta\log\log X\) primes of that sign. The intervals chosen
for the two signs can also be made disjoint from one another.
\end{abstract}
\section{Results and context}\label{sec:intro}
Write \(h(-8p)\) for the ideal class number of \(\Q(\sqrt{-8p})\).
The divisibility \(8\mid h(-8p)\) for \(p\equiv15\bmod16\) and the
criterion used below are recalled in \cite[pp.~1--4 of the accepted
manuscript]{Mil}. On this progression put
\[
 e_p=\begin{cases}
 1&16\mid h(-8p),\\
 -1&8\parallel h(-8p),
 \end{cases}
 \qquad
 \PP_\sigma=\{p\text{ prime}:p\equiv15\bmod16,\ e_p=\sigma\}.
\]
We write \(e(t)=\exp(2\pi i t)\). Throughout the paper,
\begin{equation}\label{eq:window}
 0<\Delta\le1/48,\qquad H=X^{13/16+\Delta},\qquad L=\log X .
\end{equation}
We fix \(\Delta\) before letting the real number \(X\) tend to infinity.

\begin{theorem}\label{th:main}
Fix \(0<c\le1\). For every \(\eps>0\),
\begin{equation}\label{eq:main}
 \sup_{\substack{J\subset[cX,2X],\,|J|\le H\\\alpha\in\R}}
 \left|\sum_{\substack{p\in J\\p\equiv15\bmod16}}
         e_p\,(\log p)\,e(\alpha p)\right|
 \ll_{c,\Delta,\eps} H X^{-\Delta^2/5+\eps}.
\end{equation}
Here \(J\) ranges over real intervals with either endpoint convention.
The right side uses the common upper bound \(H\) on their lengths.
\end{theorem}

\begin{theorem}\label{th:cluster}
Let \(k=\lfloor L^{1/20}\rfloor\). For every sufficiently large \(X\)
there are two families \(\mathcal I_+,\mathcal I_-\) of closed
intervals in \((X,X+H]\), all pairwise disjoint, such that for
\(\sigma=\pm1\)
\begin{align}
 \#\mathcal I_\sigma &\ge H\exp(-C_\Delta k^{1/6}\log L),\label{eq:count}\\
 |I|&\le32 k\log k\le L^{1/3},\nonumber\\
 \#(I\cap\PP_\sigma)&\ge\frac{\Delta^2}{400000}\log L
 \qquad (I\in\mathcal I_\sigma).\label{eq:hits}
\end{align}
The threshold for \(X\) and \(C_\Delta>0\) may depend on \(\Delta\).
\end{theorem}

The two signs have separate intervals. There is no requirement on
other primes in an interval or on consecutiveness. Theorem~\ref{th:main}
makes no assertion at \(\Delta=0\) or for a choice of \(\Delta\) tending
to zero with \(X\).

\subsection{What changes in a short interval}
Milović \cite[Theorem~2 and (1.1)--(1.3)]{Mil} proves
\[
 \sum_{\substack{p\le X\\p\equiv15\bmod16}}e_p
 \ll_{\eps} X^{149/150+\eps}.
\]
This is the stronger of the two exponents in his Theorems~1 and~2.
Partial summation gives the same exponent with logarithmic weights.
Li and Xu \cite[Theorem~4.2, (4.5)--(4.6), Corollary~4.3]{LX} also
treat the twist by \((-1)^{(p+1)/16}=e(1/32)e(p/32)\), which
separates \(15\) and \(31\bmod32\). Subtraction of such long sums
gives no saving at the lengths in \eqref{eq:window}. Conversely,
summing \eqref{eq:main} over adjacent windows in each dyadic block
at \(\Delta=1/48\) gives the weaker exponent \(1-1/11520+\eps\)
for a long sum. The gain here
is uniformity in the location of the interval and the real frequency.

Friedlander and Iwaniec \cite[Theorem~2]{FI} study the Jacobi spin
of Gaussian primes. Friedlander, Iwaniec, Mazur and Rubin
\cite[Theorem~1.1]{FIMR} treat a different spin in totally real
cyclic extensions of degree at least three. The arithmetic input
for the present field is Milović's spin identity. In his
Propositions~6 and~7 the untwisted ideal sums have bounds of
orders \(X^{5/6+\eps}\) and
\((M+N)^{1/12}(MN)^{11/12+\eps}\), respectively, with bilinear
coefficients as in his (3.3). Here even
\(X^{5/6}\) can exceed the entire length available for summation.
Moreover a real frequency on a product survives Cauchy's inequality
as a quadratic phase in the two coordinates of a real quadratic
integer.

The scalar shift estimate used below is a form of the mixed Burgess
method \cite{HP,Kerr}. For the two-dimensional shift we keep both
linear frequencies and the norm frequency. Mean values for
translation-dilation invariant systems \cite{PPW} give the relevant
unweighted count. We need the count with ideal divisibility
constraints on particular differences of shifts. We obtain it by
reserving two variables on the same side of the moment equation.
This leaves a summable loss from the prime ideals where roots collide.
In the balanced range we take longer shifts in a direction nearly
tangent to a level set of the norm. The input points from all
directions lie in one enlarged band. A congruence between two
records from possibly different directions then implies an equality
in the ring, and the original interval bounds the number of records
with that ratio.

\subsection{From signs to clusters}
Theorem~\ref{th:cluster} uses Maynard's sieve for dense subsets
\cite{May}. The new distribution input concerns the two sets
\(\PP_\sigma\). We combine \eqref{eq:main} with an unsigned
short-interval estimate in which one exceptional prime can be
excluded for all shifts at once. The latter uses classical zero
density and zero-free regions. A saving of an arbitrary fixed power of \(\log X\) would by itself
fall short of Maynard's Hypothesis~1 in the growing dimension used here.
We give the sieve argument, including its constants and the even
local factor. This also specifies the precise disjointness in
\eqref{eq:count}.

For comparison, Thorner \cite{Tho} treats Chebotarev sets for a
fixed Galois extension in short intervals. Khale, O'Kuhn, Panidapu,
Sun and Zhang \cite{KOP} impose narrow ideal class and angular
conditions in a fixed field. Neither framework identifies the
varying class number sign here with a fixed Frobenius condition.
For ordinary primes in a progression, Radomskii \cite{Rad} obtains
a growing number of consecutive primes in small intervals when
the starting primes range over a dyadic interval. Further precise
comparisons are recorded in the accompanying source notes.

\subsection{Conventions}
Until the end of the proof of Theorem~\ref{th:main}, write
\(A\lesssim B\) if \(A\ll_{c,\Delta,\eps} X^{\eps} B\) for each
\(\eps>0\). Constants may also depend on fixed moment orders and
fixed test functions. All arithmetic parameters in such estimates
have at most polynomial size in \(X\). We put
\begin{equation}\label{eq:pars}
 \delta=\frac3{16}-\Delta,\qquad h=H/X=X^{-\delta},\qquad
 R_0=X^{3/16},\qquad j=\lceil1/\Delta\rceil.
\end{equation}
We use \(\T=\R/\Z\) with probability Haar measure. The letter \(h\)
without an argument denotes the relative length, and \(\tau(n)\)
denotes the divisor function.

\section{The spin and its convolution sums}\label{sec:arith}
Let \(\OO=\Z[\sqrt2]\). We identify \(w=a+b\sqrt2\) with \((a,b)\),
write \(\bar w=a-b\sqrt2\), \(\nu w=w\bar w=a^2-2b^2\), and use
\(|w|=\max(|a|,|b|)\) for the coordinate size. The absolute norm of a
nonzero integral ideal is \(\N\fa\). Put \(E=3+2\sqrt2\).

\subsection{Generators and the prime normalization}
Rounding both coordinates of a quotient gives an error of absolute
norm at most \(1/2\). Thus \(\OO\) is Euclidean. The unit \(1+\sqrt2\)
has norm \(-1\), and the totally positive units are the powers of
\(E\). Each nonzero integral ideal has a unique generator in
\[
 \Dcal=\{(a,b):a>0,\ -a<2b\le a\}.
\]
Indeed, the ratio of the two embeddings runs through an interval with
endpoints \(E^{-1}\) and \(E\), and multiplication by \(E\) multiplies
this ratio by \(E^2\). See also \cite[Lemma~14]{Mil}.
For a totally positive element write
\([w]=(b/a)\) if \(a\) is odd, with the Jacobi symbol extended by
zero on nonunits, and put \([w]=0\) if \(a\) is even.

For Dirichlet characters \(\phi,\psi\bmod16\), including imprimitive
characters, put
\begin{align}
 a_{\phi,\psi}((w))&=\phi(-\nu w)
       \sum_{i=0}^3\psi((E^iw)_1)[E^iw],\label{eq:weight}\\
 b_{\phi,\psi}(n)&=\sum_{\N\fa=n}a_{\phi,\psi}(\fa),\qquad
 b(n)=\frac1{128}\sum_{\phi,\psi\bmod16}b_{\phi,\psi}(n).\label{eq:b}
\end{align}
The first subscript of a coordinate vector denotes its constant
coordinate. The sum in \eqref{eq:weight} is independent of the totally
positive generator, by the invariance under \(E^4\) in
\cite[Proposition~2, (3.4)--(3.5) and Lemma~13]{Mil}.

For every prime \(p\),
\begin{equation}\label{eq:projection}
 b(p)=\begin{cases} e_p & p\equiv15\bmod16,\\0&\text{otherwise}.\end{cases}
\end{equation}
Indeed, character orthogonality selects \(-p\equiv1\bmod16\) and
\((E^iw)_1\equiv1\bmod16\). For the selected primes the two prime
ideals are conjugate. If \(p=a^2-2b^2\), then \(b\) is odd and
\(a^2\equiv1\bmod16\). The four residues
\(a,3a+4b,a+8,3a+4b+8\) are \(1,7,9,15\) in some order.
For a selected representation \(p=u^2-2v^2\), \(u>0\),
\(u\equiv1\bmod16\), the Leonard--Williams criterion in the
form proved by Milović \cite[Proposition~1 and (1.1)--(1.3)]{Mil}
gives \(e_p=(v/u)\). Changing the sign of \(v\) has no effect.
Thus the two prime ideals contribute the same sign, and the
normalization is \(2\cdot8^2\).

Fix \(\phi,\psi\) and abbreviate \(a_{\phi,\psi}\) to \(a_0\)
and \(b_{\phi,\psi}\) to \(b_0\). A generator is primitive when
its coordinates are relatively prime. An ideal with nonzero
weight is odd and primitive. At each rational prime in its norm
only one of the two split prime ideals can occur, with arbitrary
positive multiplicity. Indeed, an inert prime ideal or the product
of conjugate split prime ideals would give a rational common factor.
It follows that
\begin{equation}\label{eq:rational}
 b_0(ml)=\sum_{\substack{\N\mathfrak m=m\\\N\mathfrak l=l}}
            a_0(\mathfrak m\mathfrak l),\qquad
 |b_0(n)|\le4\tau(n).
\end{equation}
Even when \(m,l\) have common factors, their exponents uniquely split
each ideal of nonzero weight. Any multiple counting of a nonprimitive
product contributes zero. The number of ideals of norm \(n\) is at
most \(\tau(n)\), by prime ideal factorization.

\subsection{Multiplication}
Let \(\chi_{\fa}\) denote the quadratic symbol modulo an odd ideal
\(\fa\), the product of the residue field characters with multiplicities
and with value zero on nonunits. For odd, primitive, totally positive
\(z,w\), Milović's identity \cite[(6.5)--(6.7) and Proposition~8]{Mil}
gives
\begin{equation}\label{eq:spin}
 [E^izw]=\epsilon_i(z,w)[E^iz][w]\,
    \chi_{(E^iz)}(\overline{E^iz})\,\chi_{(\bar z)}(w).
\end{equation}
Here \(\epsilon_i(z,w)\in\{\pm1\}\) is fixed by \(i\) and the
coordinate classes modulo \(16\). In the last factor we used
\(\chi_{(E^iz)}(\bar w)=\chi_{(\bar z)}(w)\).
The bar on the modulus matters. For example \(z=3+\sqrt2\),
\(w=3-\sqrt2\) have nonprimitive product \(7\), and the last
character vanishes. The same vanishing holds in \eqref{eq:spin}
whenever the product is nonprimitive. We will first fix the
residue classes and \(i\), so an explicit formula for the
constant sign is unnecessary.

\subsection{Splitting the von Mangoldt weight}
Use the rational Dirichlet convolution identity
\begin{equation}\label{eq:vaughan}
 \Lambda=\Lambda_{\le R_0}+\mu_{\le R_0}*\log
 -\mu_{\le R_0}*\Lambda_{\le R_0}*\one
 +\mu_{>R_0}*\Lambda_{>R_0}*\one .
\end{equation}
Subscripts restrict the argument of a function. This form of
Vaughan's identity follows from \(\Lambda*\one=\log\) and
\(\mu*\one=\one_{n=1}\). Apply it inside the sum with \(b_0(n)e(\alpha n)\)
over \(n\in J\). The first term is empty for large \(X\). For
the third term keep the signed coefficient
\[
 c_3(d)=-\sum_{\substack{ab=d\\a,b\le R_0}}\mu(a)\Lambda(b),
 \qquad |c_3(d)|\le\log d .
\]
When \(R_0<d\le R_0^2\), the other factor is at least
\(cX^{5/8}>R_0\). We estimate this part as a bilinear sum together
with the last term of \eqref{eq:vaughan}, whose two factors are
\(\mu_{>R_0}\) and \(\Lambda_{>R_0}*\one\). The remaining terms use
\begin{equation}\label{eq:shortd}
 A_d(J')=\sum_{\substack{n\in J'\\d\mid n}} b_0(n)e(\alpha n),
 \qquad d\le R_0,\quad J'\subset J .
\end{equation}
The term \(d=1\) has coefficient \(\mu(1)=1\) in the second
convolution. Partial summation for its logarithmic factor and
the bound for \(c_3\) give a total
\(\ll L\sum_{d\le R_0}\sup_{J'\subset J}|A_d(J')|\).

For the bilinear sums use left-open dyadic intervals starting at
\(R_0\), absorbing end restrictions in the coefficients. Write
\(R_0\le N\le M\) and \(Y=MN\asymp_c X\). Order the ideal factors
by these lengths before applying \eqref{eq:spin}. Remove factors
which are themselves even or nonprimitive. On fixing \(i\) and
both residue classes modulo \(16\), the factors in \eqref{eq:weight}
from \(\phi,\psi\) are constant. Equations \eqref{eq:rational}
and \eqref{eq:spin} reduce the problem to
\begin{equation}\label{eq:bil}
 B=\sum_w A_w\sum_z C_z\,\chi_{(\bar z)}(w)
       e(\alpha\nu w\,\nu z)\one_J(\nu w\,\nu z).
\end{equation}
Here \(w,z\) are canonical generators, with
\(M<\nu w\le2M,\ N<\nu z\le2N\), and
\(|A_w|,|C_z|\lesssim1\). The original product interval remains
inside the sum.

\section{Complete moments for a quadratic phase}\label{sec:mom}
We first record some elementary properties of ideal lattices. If
\(A=\N\fa\), then \(A\mid|\nu z|\) for \(0\ne z\in\fa\), so the
spacing in a coset is \(\gg\sqrt A\). A basis is \(w,\sqrt2w\) with
\(w\) the canonical generator. Both vectors have size \(O(\sqrt A)\)
and the covolume is \(A\). Counting the fundamental cells that meet
the boundary shows that in a parallelogram of area \(a\) and
perimeter \(b\) the number of points of any coset is
\begin{equation}\label{eq:lattice}
 a/A+O(1+b/\sqrt A).
\end{equation}
In particular the number in a box of side \(O(\sqrt F)\) is
\(O(1+F/A)\). In a box contained in \(\{|z|\le C\sqrt F\}\), for fixed \(C\), a fixed value
\(0<|\nu z|=n\ll F\) occurs \(O(\tau(n)\log(2F))\) times. There
are at most \(\tau(n)\) ideals of norm \(n\). Both embeddings of
\(z\) have absolute value between \(\gg n/\sqrt F\) and \(O(\sqrt F)\),
so each ideal contributes \(O(\log(2F))\) unit multiples. For
\(n\asymp F\) the latter bound is \(O(1)\).

Let \(\fq=\ff^2\fd\) be odd, with \(\fd\) squarefree as an ideal.
Put \(Q=\N\fq\), \(D=\N\fd\). In our application all primes of
\(\fq\) lie over split rational primes, so their residue fields are
prime fields. We assume this here. The integer \(D\) need not be
squarefree. For an integer \(P\ge1\) and real \(V\ge1\) define
\begin{align*}
 \Phi_P(b)&=\sup_{\lambda,\gamma\in\T}
     \left|\sum_{v=1}^P\chi_{\fq}(b+v)e(\lambda v^2+\gamma v)\right|,\\
 \V&=\{v\in\OO:0\le v_1,v_2<\sqrt V\},\\
 F_V(b)&=\sup_{\theta\in\T^3}
    \left|\sum_{v\in\V}\chi_{\fq}(b+v)
          e(\theta_0\nu v+\theta_1v_1+\theta_2v_2)\right|.
\end{align*}

\begin{lemma}\label{lem:moment}
For fixed integers \(r\ge2\) and \(m\ge4\) we have
\begin{align}
 \sum_{b\bmod\fq}\Phi_P(b)^{2r}
 &\lesssim QP^3(P^r+D^{-1/2}P^{2r}),\label{eq:scalmom}\\
 \sum_{b\bmod\fq}F_V(b)^{2m}
 &\lesssim Q(V^{m+2}+D^{-1/2}V^{2m}).\label{eq:planmom}
\end{align}
Equation \eqref{eq:scalmom} also holds with \(Q=D\) an odd squarefree
rational modulus, \(b\) ranging modulo \(D\), and \(\chi=(\cdot/D)\).
\end{lemma}
\begin{proof}
If \(S\) is either trigonometric polynomial in the definitions and
\(S^l=\sum_{\xi}c_\xi e(\xi\cdot\theta)\), then
\[
 \sup_\theta |S|^{2l}\le
       \#\{\xi:c_\xi\ne0\}\sum_\xi|c_\xi|^2
       =\#\{\xi:c_\xi\ne0\}\int |S|^{2l}.
\]
The support bounds for \(l=r,m\) are \(O_r(P^3)\) and \(O_m(V^2)\).
For the second one the three spans are \(O_m(V),O_m(\sqrt V)\)
and \(O_m(\sqrt V)\). In the integrated moments expand and sum over
\(b\) before taking absolute values. A tuple of \(2l\) shifts gives
the complete sum
\[
 C(\mathbf v)=\sum_{b\bmod\fq}\chi_{\fq}
               \left(\prod_{i=1}^{2l}(b+v^{(i)})\right).
\]
Tuples in which no shift occurs exactly once have at most \(l\)
distinct entries. Their number is \(O_l(P^l)\) or \(O_l(V^l)\),
and each costs at most \(Q\).

In all other tuples mark an entry occurring exactly once, say the
first, interchanging the two sides of the moment if needed. Let
\(\fa\) be the product of the prime ideals of \(\fd\) dividing at
least one difference \(v^{(1)}-v^{(i)}\) with \(i\ne1\). For
\(\fp^e\parallel\fq\), the local sum has \((\N\fp)^{e-1}\) lifts
of each residue field term. An even exponent still gives zero on
nonunits, and we use the trivial bound at such a factor. For an odd
exponent with \(\fp\nmid\fa\) the polynomial has a simple root,
so the Weil bound for a quadratic character gives \(O_l(\sqrt{\N\fp})\)
over the residue field \cite[Lemma~3.1]{HP}. Use the trivial bound
at the other primes. By the Chinese remainder theorem, with
\(A=\N\fa\),
\begin{equation}\label{eq:root}
 |C(\mathbf v)|\lesssim QD^{-1/2}A^{1/2}.
\end{equation}
Assign each prime of \(\fa\) to one actual difference which it
divides. Write \(\fa_i\) for the product assigned to position \(i\),
and \(A_i=\N\fa_i\). There are at most
\((2l)^{\omega(\fd)}\lesssim1\) assignments including the option
that a prime is good. Here \(\omega\) counts distinct prime factors.
This bound and the corresponding bound for products of local
constants follow from the divisor bound, since there are at most
two ideal primes above each rational prime.

For scalar shifts discard the two orthogonality constraints after
\eqref{eq:root}. Write \(\fa_i\cap\Z=m_i\Z\) with \(m_i>0\).
When a marked tuple exists,
\[
 \sqrt{A_i}\le m_i,\qquad m_i\mid v^{(1)}-v^{(i)}\ne0 .
\]
The first inequality follows from \((m_i)\subseteq\fa_i\).
Consequently each position after the first costs \(O(P/m_i)\)
choices. Their product absorbs \(A^{1/2}\), also when both
orientations over a rational prime go to the same difference.
This proves \eqref{eq:scalmom}. For an integer modulus use the
assigned rational divisor itself for \(m_i\), with the identical
argument.

For the two-dimensional shifts retain both vector coordinates
and the signed norm in the moment equations
\begin{equation}\label{eq:ortho}
 \sum_{i\le m}v^{(i)}=\sum_{i>m}v^{(i)},\qquad
 \sum_{i\le m}\nu v^{(i)}=\sum_{i>m}\nu v^{(i)}.
\end{equation}
For an assignment that occurs, \(A_i\mid|\nu(v^{(1)}-v^{(i)})|\)
and this nonzero integer is \(O(V)\). After fixing the first
position, the lattice estimate gives \(O(V/A_i)\) choices at
each other position. Leave out the two positions with smallest
\(A_i\) on the right of \eqref{eq:ortho}. Their product is at most
\(A^{2/m}\), by the geometric mean inequality on those \(m\)
positions. Including the first shift, the other \(2m-2\) positions
therefore have at most
\[
 O_m(V^{2m-2}A^{-1+2/m})
\]
choices. The two omitted shifts have prescribed sum \(s\) and
sum of norms \(u\). Their difference \(d\) satisfies
\(\nu d=2u-\nu s\) and \(|d|\ll\sqrt V\). If the right side is
zero then \(d=0\). Otherwise our unit count gives
\(\lesssim1\) possibilities. The sum and difference determine an
ordered pair, subject to integrality. Choosing the two positions
on the same side is essential to this argument.

The remaining exponent of \(A\) after \eqref{eq:root} is
\(-1/2+2/m\le0\). Multiplication by the frequency cost \(V^2\)
proves \eqref{eq:planmom}.
\end{proof}

In particular, the estimate used below is
\begin{equation}\label{eq:28}
 \sum_{b\bmod\fq} F_V(b)^{28}
       \lesssim Q(V^{16}+D^{-1/2}V^{28}).
\end{equation}
For \(m=14\) the factor before discarding the ideal weight is
\(A^{-5/14}\). For comparison, applied to \(x,y,x^2-2y^2\),
\cite[Theorem~2.1]{PPW} gives the unweighted
\(O_{\eps}(V^{26+\eps})\) count in \eqref{eq:ortho}. The system has
two variables, rank three, degree two and weight four. The proof
above keeps the divisibilities required in \eqref{eq:root}.

For later use we record the particular Hölder inequality
\begin{equation}\label{eq:holder}
 \sum_b I(b)F(b)
 \le\left(\sum_b I(b)\right)^{1-1/r}
       \left(\sum_b I(b)^2\sum_b F(b)^{2r}\right)^{1/(2r)}
\end{equation}
for nonnegative \(I,F\) and \(r>1\). It follows by writing
\(I=I^{1-1/r}I^{1/r}\).

\section{The short divisors}\label{sec:short}
In our application \(j=\lceil1/\Delta\rceil\ge48\).
For these orders one can also use the stronger bound in
\cite[Theorem~1]{Kerr} for primitive characters of squarefree
modulus and subdivide longer intervals. We give a direct proof
to specify the uniformity at translated endpoints.

\begin{lemma}\label{lem:scalar}
Let \(j>3\) be a fixed integer and \(D\) an odd squarefree positive
integer. For \(T\ge1\) consecutive integers in an interval \(I\)
and arbitrary real \(\beta,\gamma\), write
\[
 a_j=\frac{j-3}{4j^2},\qquad b_j=\frac1{4j}+\frac1{j^2}.
\]
Then
\begin{equation}\label{eq:short}
 \left|\sum_{n\in I\cap\Z}\leg{n}{D}e(\beta n^2+\gamma n)\right|
   \lesssim TD^{-a_j}+T^{1-1/j}D^{b_j}.
\end{equation}
The estimate is independent of the starting integer.
\end{lemma}
\begin{proof}
The trivial bound suffices for bounded \(D\) or
\(T\le D^{1/4+1/j}\). Otherwise let \(P=\lfloor D^{1/(2j)}\rfloor\)
and \(U_1=T/P\). By inclusion-exclusion, the number of integers
\(U_1\le u<2U_1\) coprime to \(D\) is
\(U_1\varphi(D)/D+O(\tau(D))\gg_{\eps} U_1X^{-\eps}\).
For each such \(u\) and \(1\le v\le P\) change variables
\(n=x+uv\) and average the identities. All \(x\) belong to an
interval \(I^+\) of \(O(T)\) consecutive integers. For fixed
\(x,u\) the original condition on \(v\) cuts out an interval.
Its indicator on \(1,\ldots,P\) is a Fourier integral with
\(L^1\) cost \(O(\log(2P))\), by the bound for the Dirichlet kernel.
This adds a real linear frequency. The phase in \(v\) is quadratic
and the character factors as \((u/D)((xu^{-1}+v)/D)\).

Let \(I_1(b)\) count the pairs \(x\in I^+,u\) with
\(xu^{-1}\equiv b\bmod D\). For fixed \(u,u'\) a collision means
\(n_0=xu'-x'u\in D\Z\). These differences are in a translated
interval of length \(O(TU_1)\), hence have \(O(1+TU_1/D)\) possible
values. For each value \(x\) lies in one class modulo
\(u/(u,u')\), and determines \(x'\). Summing over \(u,u'\), using
\(\sum_{u,u'\asymp U_1}(u,u')\ll U_1^2\log(2U_1)\), gives
\[
 \sum_b I_1(b)\ll TU_1,\qquad
 \sum_b I_1(b)^2\lesssim TU_1(1+TU_1/D).
\]
The gcd sum follows by counting common divisors with weight \(d\).
Calling the original sum \(S\), we have
\(|S|\lesssim (U_1P)^{-1}\sum_b I_1(b)\Phi_P(b)\), with rational
modulus \(D\). Equations \eqref{eq:holder} and \eqref{eq:scalmom}
give
\[
 (|S|/T)^{2j}\lesssim P^3(1+DP/T^2)(P^{-j}+D^{-1/2}).
\]
Taking the root gives \eqref{eq:short}.
\end{proof}

\begin{proposition}\label{prop:shortd}
For \(1\le d\le R_0\) we have
\begin{equation}\label{eq:type1}
 \sup_{J'\subset J}|A_d(J')|
 \lesssim \frac Hd\left\{
     \left(\frac{X^{1/4}}{\sqrt H}\right)^{2a_j}
       +X^{b_j/2}\left(\frac{\sqrt X d}{H}\right)^{1/j}\right\}.
\end{equation}
\end{proposition}
\begin{proof}
In each of the four terms in \eqref{eq:weight}, work directly
in the cone \(E^i\Dcal\), with coordinates \(a,b\) and
\(0<a\ll\sqrt X\), \(|b|\ll\sqrt X\). The determinant of the
unit transformation is one. Only odd \(a,d\) occur. If an odd prime
divides both \(a\) and \(d\), it divides \(b\) by the norm
congruence, and the symbol vanishes. Otherwise \(b\equiv\kappa a\bmod d\)
with \(2\kappa^2\equiv1\bmod d\). There are at most
\(2^{\omega(d)}\) such roots by lifting at odd primes.

Write \(a=Df^2\), \(D\) squarefree. Use the exact identity
\[
 \leg{b}{a}=\leg{b}{D}\sum_{\ell\mid(f,b)}\mu(\ell).
\]
Terms with \((\ell,D)>1\) vanish. Fix the coordinates modulo
\(16\), the root \(\kappa\), and \(\ell\mid f\). We have
\((d,\ell)=1\), and \(b\) runs in a progression of step \(16d\ell\)
invertible modulo \(D\). Splitting according to the sign of \(b\)
makes the cone and norm restrictions intervals. The character of
the progression parameter is a constant times a translated Jacobi
symbol, after taking the inverse of the step modulo \(D\). The
renumbered phase remains a real quadratic. This proves that
Lemma~\ref{lem:scalar} applies.

Index the nonempty sums by \(i'\), with lengths \(T_{i'}\) and
squarefree moduli \(D_{i'}\). Uniformly in the original subinterval,
\begin{equation}\label{eq:Ti}
 \begin{aligned}
 \#\{i'\}&\lesssim\sqrt X,&\quad
 \sum_{i'}T_{i'}&\lesssim H/d,\\
 \max T_{i'}&\ll\sqrt H/d,&
 \sum_{i'} D_{i'}^{-1/2}&\lesssim X^{1/4}.
 \end{aligned}
\end{equation}
For the first count, each \(a\) costs at most a divisor factor.
For the second, there are \(O(1+H/d)\) possible norm multiples,
each with at most a divisor factor of representations and
inclusion-exclusion multiplicity. For the third, \(b^2\) ranges
over an interval of length \(O(H)\), and \(d\le R_0<\sqrt H\).
Finally sum \(D^{-1/2}\) over \(Df^2\ll\sqrt X\) by first fixing
\(f\), with cost \(O(X^{1/4}/f)\) for each \(f\).
For the first term of \eqref{eq:short} apply
\[
 \sum T_{i'}D_{i'}^{-a_j}
 \le\left(\sum T_{i'}\right)^{1-2a_j}
     \left(\sum T_{i'}D_{i'}^{-1/2}\right)^{2a_j}.
\]
For the second use \(D_{i'}\ll\sqrt X\) and Hölder's inequality
on \(\sum T_{i'}^{1-1/j}\). Substituting \eqref{eq:Ti} proves
\eqref{eq:type1}.
\end{proof}

\section{A common interval for two short factors}\label{sec:bil}
Choose once and for all \(0\le W\in C_c^\infty(\R^2)\), at
least one on the rescaled canonical generators of norm in \((M,2M]\).
This is possible uniformly in \(M\) by the cone condition. Apply
Cauchy's inequality to the long coefficients in \eqref{eq:bil}.
Only after doing so, dominate the resulting sum of squares by
the sum over all \(y\in\OO\) with weight
\(W(y/\sqrt M)\one_{(M,2M]}(\nu y)\). This step can enlarge
the long support while retaining all the original restrictions
inside each short sum. Write
\begin{align*}
 l_i&=\nu z_i,\qquad
 K=(M,2M]\cap(J/l_1)\cap(J/l_2),\\
 \fq&=(\bar z_1\bar z_2)=\ff^2\fd,\qquad
 Q=\N\fq=l_1l_2,\quad D=\N\fd,\quad \beta=\alpha(l_1-l_2).
\end{align*}
With \(\mathcal R\) the ordered short pairs for which \(K\) contains
an integer, expansion gives
\begin{align}
 |B|^2&\lesssim M\sum_{\mathcal R}|T_K|,\label{eq:cs}\\
 T_K&=\sum_{y\in\OO}W(y/\sqrt M)\one_K(\nu y)
             \chi_{\fq}(y)e(\beta\nu y).\label{eq:TK}
\end{align}
In particular \(|K|\ll_c hM\), and \(|l_1-l_2|\ll_c hN\) since
both products with the same long norm belong to \(J\).
The product of the two real characters is precisely the character
in \eqref{eq:TK}, including its zeros.

There are \(\lesssim N\) equal-norm pairs and for each of them
\(|T_K|\lesssim hM\) by counting norm values in \(K\) and
generators in the support. Here \(hM\gg1\). Their contribution to
\(|B|/(hY)\) is at most
\begin{equation}\label{eq:diag}
 \lesssim (hN)^{-1/2}.
\end{equation}

\begin{lemma}\label{lem:near}
If \(\mathcal R'\) denotes the pairs in \(\mathcal R\) with
\(l_1\ne l_2\), then for \(0\le s\le1/4\)
\begin{equation}\label{eq:near}
 \sum_{\mathcal R'}D^{-s}\lesssim hN^{2-2s}.
\end{equation}
\end{lemma}
\begin{proof}
Set \(g=(l_1,l_2)\), \(N'=N/g\), and write
\(n_i=l_i/g=a_i^2 b_i\) with \(b_i\) squarefree. Since \(Q/D\)
is a square and \((n_1,n_2)=1\), the rational squarefree kernel
of \(Q\) is \(b_1b_2\), so \(D\ge b_1b_2\).
For a given \(n_1\) there are at most
\(2\lfloor C_c hN'\rfloor\) eligible \(n_2\), because equality
is excluded. The same holds with the indices reversed. Use
\[
 D^{-s}\le (N')^{-2s}(a_1a_2)^{2s},\qquad
 2(a_1a_2)^{2s}\le a_1^{4s}+a_2^{4s}.
\]
The sum of \(a(n)^{4s}\) for \(N'<n\le2N'\), \(n=a(n)^2 b_{\rm sf}(n)\)
with \(b_{\rm sf}(n)\) squarefree, is bounded by
\(2N'\sum_{a\le\sqrt{2N'}} a^{4s-2}\lesssim N'\).
Norm multiplicities cost only divisor factors. Summing
\(h(N/g)^{2-2s}\) over \(g\) proves \eqref{eq:near}.
\end{proof}
In particular for either moment order \(r=14,160\),
\begin{equation}\label{eq:nearapply}
 \sum_{\mathcal R'} (N^{-1}+D^{-1/2})^{1/(2r)}
     \lesssim hN^{2-1/(2r)} ,
\end{equation}
by taking \(s=0,1/(4r)\). This is where small conductors are
included in the average.

\subsection{Two-dimensional shifts for the smaller short factors}
Assume \(N\le X^{11/24}\). Take
\[
 V=N^{1/12},\qquad U=h^2 M/V\gg_c X^{37/288+2\Delta}.
\]
For the pair in \eqref{eq:TK}, let \(\U\) be the elements
invertible modulo \(\fq\) in the box
\[
 \sqrt U\le u_1\le 2\sqrt U,\qquad 0\le u_2\le\sqrt U/4 .
\]
Their absolute norms are \(\asymp U\). For any parallelogram
of area \(a\) and perimeter \(b\), inclusion-exclusion using
\eqref{eq:lattice} gives the number of invertible elements as
\begin{equation}\label{eq:units}
 a\prod_{\fp\mid\fq}(1-1/\N\fp)+O_{\eps}(X^{\eps}(1+b)).
\end{equation}
The reciprocal product is \(\lesssim1\). Choosing the internal
loss small compared with the lower bound for \(U\) gives
\(\#\U\gg_{\eps} UX^{-\eps}\). Only invertibility modulo the ideal
is imposed.

For \(u\in\U,\ v\in\V\), put \(y=x+uv\). Since
\(|uv|\ll h\sqrt M\), every possible \(x\) lies in
\[
 \A=\{x\in\OO: |x|\le C\sqrt M,\ \dist(\nu x,K)\le ChM\}
\]
for a fixed large \(C\). For any ideal of norm \(A_0\ll h^2M\)
each coset contains \(O(hM/A_0)\) points of \(\A\).
In fact, put disjoint discs of radius \(c_0\sqrt{A_0}\) about
these points. The enlarged region still has norm in an interval
of length \(O(hM)\) with positive values \(\asymp M\). For each
second coordinate the first coordinate then lies in intervals of
total length \(O(h\sqrt M)\), giving area \(O(hM)\).

Let \(I(b)\) count the pairs \(x\in\A,u\in\U\) with
\(xu^{-1}\equiv b\bmod\fq\). Then
\begin{equation}\label{eq:ordI}
 \sum_b I(b)\ll hMU,\qquad
 \sum_b I(b)^2\lesssim hMU(1+MU/Q).
\end{equation}
For the second bound fix \(u,u'\). A collision satisfies
\(n=xu'-x'u\in\fq,\ |n|\ll\sqrt{MU}\), leaving \(O(1+MU/Q)\)
differences, including zero. Put \(\fg=(u)+(u')\) and \(G=\N\fg\).
For a fixed \(n\), differences between solutions in \(x\) belong
to \((u)/\fg\), which has norm \(\asymp U/G\ll h^2M\).
Thus at most \(O(hMG/U)\) choices of \(x\) remain, each determining
\(x'\). For each \(u\), summing by common ideal divisors gives
\[
 \sum_{u'\in\U}G\ll\sum_{\fa\mid(u)}
    \N\fa\,(1+U/\N\fa)\lesssim U.
\]
These estimates prove \eqref{eq:ordI}.

We recover the original interval after the change of variables.
For each \(x,u\) use the Fourier representation of the indicator
of \(K\cap\Z\) at the integer \(\nu(x+uv)\), with \(L^1\) norm
\(O(\log(2M))\). Use Fourier inversion of \(W\) on \(\R^2\),
with fixed \(L^1\) norm of its transform. Multiplication by \(u\)
is linear in the two coordinates of \(v\), and
\[
 \nu(x+uv)=\nu x+\Tr(\bar xuv)+\nu u\,\nu v .
\]
Hence only the three frequencies in \(F_V\) occur.
Also \(\chi_{\fq}(x+uv)=\chi_{\fq}(u)\chi_{\fq}(xu^{-1}+v)\),
even if \(x\) is a nonunit. Averaging the reindexed identities
over \(u,v\) now gives
\[
 |T_K|\lesssim \frac1{UV}\sum_b I(b)F_V(b).
\]
By \eqref{eq:holder}, \eqref{eq:28} and \eqref{eq:ordI},
\begin{align*}
 \left(\frac{|T_K|}{hM}\right)^{28}
 &\lesssim\frac Q{hMU}(1+MU/Q)(V^{-12}+D^{-1/2})\\
 &=h^{-1}(1+Q/(MU))(N^{-1}+D^{-1/2}).
\end{align*}
Sum over \(\mathcal R'\) with \eqref{eq:nearapply}, insert
in \eqref{eq:cs}, and take the square root. With \eqref{eq:diag}
this proves
\begin{equation}\label{eq:ordinary}
 \frac{|B|}{hY}\lesssim (hN)^{-1/2}
       +(h^{-1}N^{-1})^{1/56}
       +\left[h^{-3}N^{-11/12}(N/M)^2\right]^{1/56}.
\end{equation}

\section{Tangential shifts for comparable factors}\label{sec:tan}
Now \(X^{11/24}\le N\le M\). At \(M\asymp N\) the final term
of \eqref{eq:ordinary} need not save a power. The quadratic term
in the norm allows displacements of size \(\sqrt{hM}\) provided
that the linear term is \(O(hM)\). We choose denominators separately
in each direction and estimate coincidences across all directions.

\subsection{Denominators and a common band}
Set
\begin{equation}\label{eq:tpars}
 t=160,\qquad P=\lfloor N^{1/t}\rfloor,\qquad
 W_0=hM/P^2,\qquad U_*=\sqrt h\,W_0 .
\end{equation}
The absolute norm of a denominator is of order \(W_0\). The number
available in one sector is of order \(U_*\) up to divisor factors.
For \(\rho=\log_X N\), using \(M\asymp_c X/N\), \(Q\asymp N^2\)
and \(P\asymp N^{1/160}\), we have
\begin{equation}\label{eq:tscales}
\begin{aligned}
 W_0&\asymp_c X^{13/16+\Delta-81\rho/80}
              \gg_c X^{49/160+\Delta},\\
 U_*&\asymp_c X^{23/32+3\Delta/2-81\rho/80}
              \gg_c X^{17/80+3\Delta/2},\\
 hW_0&\asymp_c X^{5/8+2\Delta-81\rho/80}
              \gg_c X^{19/160+2\Delta},\\
 MW_0/Q&\ll_c X^{29/16+\Delta-321\rho/80}
              \le X^{-11/1920}.
\end{aligned}
\end{equation}
For the first three bounds use \(N\ll_c X^{1/2}\).
The last exponent is largest at \(\rho=11/24,\ \Delta=1/48\).

Take \(C\ge2\) so that \(W(y/\sqrt M)\ne0\) implies
\(|y|\le C\sqrt M\). When \(\nu y\in K\) we have
\[
 |y_1|\ge\sqrt M,\qquad
 |y_2/y_1|\le\lambda_0=\sqrt{(1-C^{-2})/2}<1/\sqrt2 .
\]
For each sign of \(y_1\) divide the slope range
\([-\lambda_0,\lambda_0]\) into
\(\lceil2\lambda_0/\sqrt h\rceil\) equal intervals, assigning
every endpoint once. Each has width between \(\sqrt h/2\)
and \(\sqrt h\). Denote a sector by \(\Omega_s\) and its midpoint
slope by \(\lambda_s\). Let \(\U_s\) consist of the points invertible
modulo \(\fq\) in
\begin{equation}\label{eq:tbox}
 \sqrt{W_0}\le u_2\le 2\sqrt{W_0},\qquad
 |u_1-2\lambda_su_2|\le\sqrt{hW_0}.
\end{equation}
As \(2\lambda_0+\sqrt h<\sqrt2\) with a fixed margin for large
\(X\), we have \(|u|\le4\sqrt{W_0}\) and
\(-\nu u\asymp W_0,\ -\nu u\le8W_0\).
The area is \(2U_*\), and the perimeter is \(O(\sqrt{W_0})\).
By \eqref{eq:units} the ratio of the boundary error to the main
term is \(O_{\eps}(X^{2\eps}/\sqrt{hW_0})\). Hence uniformly in \(s\)
\begin{equation}\label{eq:tunits}
 U_*X^{-\eps}\ll_{\eps} \#\U_s\ll U_*.
\end{equation}

For \(y\in\Omega_s\) in the original support, \(u\in\U_s\) and an
integer \(1\le v\le P\), put \(x=y-uv,\ r_y=y_2/y_1\).
Equation \eqref{eq:tbox} gives
\(|u_1-2r_yu_2|\le3\sqrt{hW_0}\). Since
\(P\sqrt{W_0}=\sqrt{hM}\), we obtain
\begin{align}
 |\nu x-\nu y|
 &\le 2v|y_1|\,|u_1-2r_yu_2|+v^2|\nu u|
      \le (6C+8)hM,\label{eq:tinverse}\\
 |x-y|&\le4\sqrt{hM}.\nonumber
\end{align}
The first coordinate of \(x\) has the same sign as \(y_1\)
and absolute value at least \(\sqrt M/2\). The identity
\(x_2/x_1-r_y=v(r_yu_1-u_2)/x_1\) gives
\(|x_2/x_1-\lambda_s|\le11\sqrt h\).

Thus with \(K^+=K+[-(6C+8)hM,(6C+8)hM]\) all inverse images
lie in
\[
 \A=\{x\in\OO:|x|\le(C+4)\sqrt M,\ |x_1|\ge\sqrt M/2,\
                    \nu x\in K^+\}.
\]
Write \(\A_s\) for the subset satisfying the sign and enlarged
slope conditions just obtained. Each \(x\) belongs to at most
\(45\) such sets. Further, \(\#\A\ll hM\), since for each \(x_2\)
there are \(O(1+h\sqrt M)\) choices of \(x_1\) and
\(h\sqrt M\gg_c X^{1/16+\Delta}\).

\subsection{Exact recovery of the interval}
For the same pair of short factors, the identity obtained by changing
variables in each sector is
\begin{equation}\label{eq:tidentity}
\begin{aligned}
 T_K={}&\sum_s\frac1{P\#\U_s}
 \sum_{\substack{x\in\A_s\\u\in\U_s}}\sum_{v=1}^P
   \one_{\Omega_s}(x+uv)\one_K(\nu(x+uv))\\
 &\hspace{9mm}\cdot W((x+uv)/\sqrt M)
        \chi_{\fq}(x+uv)e(\beta\nu(x+uv)).
\end{aligned}
\end{equation}
The interval \(K^+\) restricts the records only. For fixed \(s,x,u\)
the sign and slope inequalities are linear in \(v\), with directions
reversed for negative first coordinate. The inverse image of \(K\)
under the quadratic in \(v\) is a union of at most two intervals.
Thus at most two integer segments remain, including possible
singletons. The smooth weight has supremum and total variation
\(O(1+P|u|/\sqrt M)=O(1)\). Partial summation and the interval
Fourier kernel reduce the inner sum, at logarithmic cost, to
\(\Phi_P(xu^{-1})\). The nonconstant part of its original phase is
\[
 \beta\nu(u)v^2+2\beta(x_1u_1-2x_2u_2)v .
\]
Both frequencies may depend on the record.

Let \(I_*(b)\) count all triples \((s,x,u)\) in \eqref{eq:tidentity}
with \(xu^{-1}\equiv b\bmod\fq\). Sum the counts across sectors
before applying a moment estimate. By \eqref{eq:tunits} and bounded
overlap,
\begin{equation}\label{eq:tfirst}
 |T_K|\lesssim\frac1{PU_*}\sum_b I_*(b)\Phi_P(b),\qquad
 \sum_b I_*(b)\ll hMU_* .
\end{equation}

\begin{lemma}\label{lem:collision}
For the combined set of records,
\begin{equation}\label{eq:tenergy}
 \sum_b I_*(b)^2\lesssim hMU_*.
\end{equation}
\end{lemma}
\begin{proof}
Fix one record. Another record from any sector with the same
residue gives \(n=xu'-x'u\in\fq\). By \eqref{eq:tscales},
\(
 |\nu n|\ll MW_0\ll QX^{-11/1920}.
\)
Every nonzero element of \(\fq\) has absolute norm at least \(Q\).
We conclude that
\begin{equation}\label{eq:lift}
 xu'=x'u\quad\text{in }\OO.
\end{equation}
No cancellation of a nonunit in the residue ring has been made.

Write \(\fg=(x)+(u)\) and \(G=\N\fg\).
After dividing by \(\fg\), the ideals \((x)/\fg\) and \((u)/\fg\)
are coprime, so \((x)/\fg\) divides \((x')\). Hence \(\nu x'\)
is a multiple of \(\nu x/G\asymp M/G\) in the common interval
\(K^+\) of length \(O(hM)\). There are \(O(1+hG)\) such norms.
Each gives \(\lesssim1\) choices of \(x'\), each \(x'\) determines
\(u'\) by \eqref{eq:lift}, and sector multiplicity is bounded.

There are \(\ll hMU_*\) original records \((s,x,u)\).
Allowing for representations of each norm, the constant term
in \(1+hG\) thus contributes \(\lesssim hMU_*\) ordered pairs.
For the other term only, enlarge the denominator region to
\(|u|\le4\sqrt{W_0}\). At fixed \(x\), \(G\le8W_0\), so
\[
 \sum_{\substack{s:\,x\in\A_s\\u\in\U_s}}G
 \ll \sum_{\substack{\fa\mid(x)\\\N\fa\le8W_0}}
          \N\fa\,(1+W_0/\N\fa)\lesssim W_0 .
\]
Here the number of divisors of \((x)\) is at most \(\tau(|\nu x|)^2\).
This gives \(\sum_b I_*(b)^2\lesssim hMU_*+h^2MW_0\), which is
\eqref{eq:tenergy} since \(hW_0/U_*=\sqrt h\).
\end{proof}

One can check the divisor step with rational norms alone. In
\eqref{eq:lift} put \(a=\nu x,\ w=-\nu u,\ g=(a,w)\).
Then \(a/g\mid a'\), so the same count costs \(\lesssim1+hg\).
At fixed \(x\), each \(w\asymp W_0\) has \(\lesssim1\) representatives
in the box and \(\sum_{w\le8W_0}(a,w)\le8W_0\tau(a)\).
Equation \eqref{eq:lift} is still needed to determine \(u'\).

\subsection{Conclusion of the bilinear bound}
Apply \eqref{eq:holder} only once to the combined records in
\eqref{eq:tfirst}. With \(A_*=hMU_*=h^{5/2}M^2/P^2\),
\eqref{eq:tenergy} and \eqref{eq:scalmom} give
\begin{align*}
 \left(\frac{|T_K|}{hM}\right)^{2t}
 &\lesssim \frac{QP^3}{A_*}(P^{-t}+D^{-1/2})\\
 &\lesssim h^{-5/2}(N/M)^2P^5(N^{-1}+D^{-1/2}).
\end{align*}
The three powers of \(P\) from frequency support and the two from
the denominator size both occur. For the unequal norms, sum using
\eqref{eq:nearapply} with \(r=t\). Since \(M\cdot hM\cdot hN^2=h^2Y^2\),
\eqref{eq:cs} and \eqref{eq:diag} yield
\begin{equation}\label{eq:tfinal}
 \frac{|B|}{hY}\lesssim(hN)^{-1/2}
  +\left[h^{-5/2}(N/M)^2 N^{-1+5/t}\right]^{1/(4t)}.
\end{equation}

\section{Patching the estimates}\label{sec:params}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The powers saved relative to \(H\) in \eqref{eq:type1} after
summation over \(d\le R_0\), and relative to \(hY\asymp_c H\) in
\eqref{eq:ordinary} and \eqref{eq:tfinal}, are listed below.
The equal-norm term occurs in both bilinear ranges. In this table use \(\rho=\min(\log_X N,1/2)\), so \(N\asymp_c X^\rho\).
This convention absorbs the constant in \(N\le\sqrt{2X}\).
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
 & Source & Saving or lower bound for it\\
\midrule
\(g_1\)&\eqref{eq:type1}, first term & \(a_j(5/16+\Delta)\)\\
\(g_2\)&\eqref{eq:type1}, second term & \(\Delta/j-1/(2j^2)\)\\
\(g_3\)&equal norms& \((\rho-\delta)/2\ge\Delta/2\)\\
\(g_4\)&\eqref{eq:ordinary}, middle&\((\rho-\delta)/56\ge\Delta/56\)\\
\(g_5\)&\eqref{eq:ordinary}, last&
\((2-3\delta-37\rho/12)/56\ge(7/288+3\Delta)/56\)\\
\(g_6\)&\eqref{eq:tfinal}, last&
\((2-5\delta/2-97\rho/32)/640\ge(1/64+5\Delta/2)/640\)\\
\bottomrule
\end{tabular}
\end{center}
For example, the second exponent follows by substituting
\(d=R_0\) in \eqref{eq:type1}. The endpoints for the last two
rows are \(11/24\) and \(1/2\), with \(N\ll_c X^{1/2}\) in the
last row. With \(z=1/(j\Delta)\) we have \(48/49\le z\le1\),
\(g_2/\Delta^2=z-z^2/2\), and \(1-3/j\ge15/16\).
For the last four rows the displayed lower bounds divided by
\(\Delta^2\) decrease as \(\Delta\) increases. Consequently
\begin{equation}\label{eq:constants}
 \frac{g_i}{\Delta^2}\ge
 \left(\frac{675}{196},\frac{1200}{2401},24,
             \frac67,\frac{25}7,\frac{39}{160}\right)_i.
\end{equation}
The least lower bound exceeds \(1/5\) by \(7/160\).
Since all moment orders are fixed, one may choose the internal
losses sufficiently small that their product, including logarithms
from dyadic subdivision and partial summation, is at most
\(O_{c,\Delta}(X^{7\Delta^2/320})\).
This proves the required estimate for \(\Lambda b_0\) by
\eqref{eq:vaughan}. Proper prime powers contribute
\(\lesssim X^{1/2}\) by \eqref{eq:rational}. Average the 64 pairs
of characters as in \eqref{eq:b} and use \eqref{eq:projection}.
\end{proof}

The range is open at \(13/16\) for a concrete reason. If one
sets \(\Delta=0\) and changes \(R_0\) to \(X^r\), the equal-norm
bound needs \(r>3/16\) for power saving, whereas the second term
of \eqref{eq:type1} needs \(r<3/16-1/(2j)\).
These requirements concern this proof only.

\section{Distribution with one common excluded prime}\label{sec:dist}
We begin the proof of Theorem~\ref{th:cluster}. From this point on we track logarithmic factors explicitly.
We now set
\begin{equation}\label{eq:level}
 \theta=\Delta^2/10\le1/23040,\quad Q=X^\theta,\quad
 T=X^{1/5},\quad Z=(L/\log L)^{1/3}.
\end{equation}
Positive constants denoted by \(c_1\) may decrease from line to
line. They are independent of the positions of the intervals.
Here \(J\subset[X,2X]\) has length at most \(H\).
Write \(\Theta(J;16q,a)=\sum\log p\) over primes \(p\in J\)
with \(p\equiv a\bmod16q\). Write \(S(J;16q,a)=\sum e_p\log p\)
over the same primes subject also to \(p\equiv15\bmod16\).

\begin{proposition}\label{prop:dist}
There is a single \(B=1\) or an odd prime \(B\le\exp\sqrt L\)
such that
\begin{align}
 \sum_{q\le Q}\max_a\sup_J |S(J;16q,a)|
 &\ll_\Delta H X^{-\theta/2},\label{eq:signdist}\\
 \sum_{\substack{q\le Q\\(q,B)=1}}\max_{(a,16q)=1}
 \sup_J\left|\Theta(J;16q,a)-\frac{|J|}{\varphi(16q)}\right|
 &\ll_\Delta H\exp(-c_1Z).\label{eq:usdist}
\end{align}
\end{proposition}
\begin{proof}
On the support of the signed sum, if \(a\equiv15\bmod16\),
\[
 \one_{p\equiv a\bmod16q}
   =\frac1q\sum_{v=0}^{q-1}e\left(\frac{v(p-a)}{16q}\right).
\]
For other \(a\) the signed sum is zero. Theorem~\ref{th:main},
with \(\eps=\theta/2\), proves \eqref{eq:signdist}, since the
frequency average has total absolute weight one.

\medskip\noindent\textit{The explicit formula and removal of smoothing.}
We give the details needed for a moving interval and a growing
sieve dimension. Put \(V_0=X^{81/100}\), take a nonnegative smooth
function \(\xi\) of integral one supported on \([-1,1]\), and set
\(F=\one_J*(V_0^{-1}\xi(\cdot/V_0))\) with real convolution.
Replacing the interval weight by \(F\) in a sum against
\(\Lambda(n)\chi(n)\) costs \(O(V_0 L)\), also when \(|J|<V_0\),
because only the two endpoint neighborhoods change. Moreover
\(\int F=|J|\) and \(\|F^{(l)}\|_1\ll_l H V_0^{-l}\).
Its Mellin transform satisfies, by integration by parts,
\begin{equation}\label{eq:mellin}
 |\widetilde F(\sigma+it)|
   \ll_l H X^{\sigma-1}(1+|t|V_0/X)^{-l}
       \qquad(-1/2\le\sigma\le2).
\end{equation}

For a primitive character \(\chi\) of conductor \(r\le16Q\),
including the conductor one character, let
\(\rho=\beta+i\gamma\) run over its nontrivial zeros with multiplicity.
Mellin inversion and a shift from \(2\) to \(-1/2\) give
\begin{equation}\label{eq:expform}
 \begin{aligned}
 \left|\sum_{n\in J}\Lambda(n)\chi(n)-\one_{r=1}|J|\right|
 &\ll H\sum_{|\gamma|\le2T} X^{\beta-1}\\
 &\quad +V_0 L+HLX^{-1/2}.
 \end{aligned}
\end{equation}
Indeed the integrand is \((-L'/L)(s,\chi)\widetilde F(s)\).
The pole at one gives the integral of \(F\). A trivial zero at
zero costs \(O(H/X)\), by \eqref{eq:mellin}. The usual local
zero count \(O(\log(r(|t|+3)))\) in a unit interval and the
partial fraction expansion of \(L'/L\) allow horizontal sides
at heights tending to infinity, at distance
\(\gg1/\log(r(|t|+3))\) from the ordinates of all zeros.
There the logarithmic derivative is \(O(\log^2(r(|t|+3)))\).
On the left side the functional equation gives
\(O(\log(r(|t|+3)))\), so the integral is
\(O(HX^{-3/2}(X/V_0)L)\). These standard explicit formula inputs
are given, for example, in \cite[Chs.~14--20]{Dav}.
For \(|\gamma|>2T\), apply \eqref{eq:mellin} with \(l=70\)
and sum the local counts on doubling intervals. This costs
\[
 \ll HTL(TV_0/X)^{-70}=HLX^{-1/2}.
\]
For the remaining zeros the bound is uniform even near zero,
because \(\widetilde F\) is entire.

\medskip\noindent\textit{Small conductors.}
Apply Landau--Page with conductor limit \(D_*=\exp\sqrt L\) in
the form of \cite[Lemma~7.1 and Corollary~6]{FG}. Take \(B=1\)
if there is no exceptional character, and otherwise the largest
prime factor of its conductor. In the latter case \(B\gg\log\log D_*\),
so it is odd for large \(X\). For \(r\le D_*\) with \((r,B)=1\)
the cited result gives \(1-\beta\gg 1/\sqrt L\) for
\(|\gamma|\le10\). At larger heights use \cite[Theorem~1.1]{Kha},
whose zero-free region for \(r\ge3,\ |\gamma|\ge10\) has width
\[
 \big(10.5\log r+
 61.5(\log|\gamma|)^{2/3}(\log\log|\gamma|)^{1/3}\big)^{-1}.
\]
For \(r=1\) use the principal character modulo \(3\) at these
heights. There is no primitive character of conductor \(2\).
Thus every relevant small conductor satisfies
\begin{equation}\label{eq:zfr}
 L(1-\beta)\ge c_1 Z\qquad (|\gamma|\le2T).
\end{equation}

\medskip\noindent\textit{Weights of primitive characters.}
After orthogonality in the units modulo \(16q\), replace each
character by its inducing primitive character. The changed prime
powers with base dividing \(16q\) cost \(O(L^2)\) per character.
Every primitive character of conductor \(r\mid16q\) induces just
one character. Its weight in the sum of errors is
\begin{equation}\label{eq:wr}
 w_r=\sum_{\substack{q\le Q,\ (q,B)=1\\r\mid16q}}\frac1{\varphi(16q)}
 \le\frac1{\varphi(r)}\sum_{j\le16Q/r}\frac1{\varphi(j)}
 \ll \frac{L^2}{r}.
\end{equation}
Here \(\varphi(rj)\ge\varphi(r)\varphi(j)\) and
\(j/\varphi(j)=\sum_{d\mid j}\mu^2(d)/\varphi(d)\).
In particular \(w_r=0\) if \((r,B)>1\). Denoting the number of
primitive characters by \(\varphi^*(r)\), we have the exact identity
\begin{equation}\label{eq:weightid}
 \sum_{r\le16Q}\varphi^*(r)w_r=\#\{q\le Q:(q,B)=1\}.
\end{equation}

\medskip\noindent\textit{The zero sum.}
Montgomery's density theorem \cite[Theorem~1, (4)--(5)]{Mon}
gives, writing \(N(\sigma,2T,\chi)\) for the number of zeros with
\(\beta\ge\sigma,\ |\gamma|\le2T\),
\begin{equation}\label{eq:density}
 \sum_{r\le16Q}\sum_{\chi\bmod r}^{*}N(\sigma,2T,\chi)
 \ll \big(2(16Q)^2T\big)^{3(1-\sigma)}L^{14}
                  \qquad(1/2\le\sigma\le1).
\end{equation}
The star restricts to primitive characters. We have enlarged
the coefficients \(3/(2-\sigma)\) up to \(4/5\) and
\(2/\sigma\) above \(4/5\) to \(3\). A possible boundary zero
in a strict version of the estimate is handled by a limit, or
at \(1/2\) by the total zero count.

For \(\beta\ge1/2\) group the zeros by \(j=\lfloor L(1-\beta)\rfloor\).
Since \(3\log(2(16Q)^2 T)\le0.61L\) for all large \(X\), the
unweighted sum of \(X^{\beta-1}\) in each group is
\(\ll L^{14}\exp(-0.39j)\), by \eqref{eq:density} at
\(\max(1/2,1-(j+1)/L)\).
For \(r\le D_*\) with nonzero weight the sum starts at \(c_1 Z-1\)
by \eqref{eq:zfr}. For \(r>D_*\) it may start at zero, but
\(w_r\ll L^2/D_*\). The weighted total on this half is
\(\ll L^{16}(\exp(-c_1 Z)+D_*^{-1})\).
On \(\beta<1/2\) the local zero count and \eqref{eq:weightid}
give \(O(QTLX^{-1/2})\). No zero-free region at large conductors
has been assumed.

Only the principal character supplies the length term in
\eqref{eq:usdist}. By \eqref{eq:weightid} the total cost of
\eqref{eq:expform} outside the zero sum, induction and removal
of proper prime powers is
\[
 \ll Q\big(V_0L+HLX^{-1/2}+\sqrt X L^2\big)
        \ll H\exp(-c_1 Z).
\]
Here \(13/16-81/100-\theta\ge283/115200>0\). All bounds were
uniform in \(J,a\) before the moduli were summed, proving
\eqref{eq:usdist}.
\end{proof}

\subsection{Removing logarithmic weights}
Let \(P_\sigma(J;q,a)\) count the primes of \(\PP_\sigma\)
in \(J\) congruent to \(a\bmod16q\), and \(P_\sigma(J)\)
their total in \(J\). Restrict the maximum over \(a\) below to
\((a,16q)=1,\ a\equiv15\bmod16\). Put
\[
 I_J=\int_J\frac{\dd t}{\log t},\qquad
 \Phi(q)=\frac{\varphi(16q)}8=2^{v_2(q)}\varphi(q_{\rm odd}).
\]
On the progression the class indicator is \((1+\sigma e_p)/2\).
Partial summation in Proposition~\ref{prop:dist} yields
\[
 \sum_{\substack{q\le Q\\(q,B)=1}}\max_a\sup_J
 \left|P_\sigma(J;q,a)-\frac{I_J}{2\varphi(16q)}\right|
 \ll_\Delta \frac H L\exp(-c_1 Z).
\]
Indeed for endpoints \(u,v\) the total variation factor including
the terminal weight is \(1/\log v+\int_u^v\dd t/(t\log^2t)=1/\log u\).
Taking \(q=1\) gives \(P_\sigma(J)=I_J/16+
O_\Delta(H\exp(-c_1Z)/L)\). Since \(\sum_{q\le Q}1/\Phi(q)\ll L\),
\begin{equation}\label{eq:center}
 \sum_{\substack{q\le Q\\(q,B)=1}}\max_a\sup_J
 \left|P_\sigma(J;q,a)-\frac{P_\sigma(J)}{\Phi(q)}\right|
 \ll_\Delta H\exp(-c_1 Z).
\end{equation}
The exact integral cancels. For general \(J\subset[X,2X]\), a separate estimate
\(I_J-|J|/L=O(H/L^2)\) would be too large for this argument. For even \(q\),
\(\Phi(q)=2\varphi(q)\). Already for \(q=2\) there are two
classes \(15,31\bmod32\) to share the total.

\subsection{The same family of forms for both signs}
Let \(h_1<\cdots<h_k\) be the first \(k\) primes exceeding \(k\),
so \(h_k\le2k\log k\) for large \(k\) by the prime number theorem.
Write \(d_h=h_k-h_1\), and put
\begin{align}
 L_i(n)&=16(n+h_i)+15,\nonumber\\
 \A&=\Z\cap\big((X-15)/16-h_1,\ (X+H-15)/16-h_k\big],
        \qquad M=\#\A .\label{eq:forms}
\end{align}
Thus \(M=H/16-d_h+O(1)\). The forms are admissible. At \(2\)
all are odd. For odd primes \(p\le k\) choose \(16n+15\equiv0\bmod p\).
At \(p>k\) at most \(k\) classes are excluded.
For \(n\in\A\), \(L_i(n)\) traverses the integers congruent
to \(15\bmod16\) in
\[
 J_i=(X+16(h_i-h_1),\,X+H-16(h_k-h_i)] .
\]
Fix \(\sigma\). Put \(P_i=P_\sigma(J_i)\), and let \(P_i(q,a)\)
count the same hits subject to \(n\equiv a\bmod q\). This last
condition is exactly \(L_i(n)\equiv L_i(a)\bmod16q\). We obtain
\(P_i\sim M/L\) uniformly and
\begin{equation}\label{eq:E}
 \begin{aligned}
 E(q)&=\max_{i\le k}\ \max_{(L_i(a),q)=1}
                 |P_i(q,a)-P_i/\Phi(q)|,\\
 \sum_{\substack{q\le Q\\(q,B)=1}}E(q)
      &\ll_\Delta H\exp(-c_1 Z)\ll_\Delta H L^{-100k^2-3}.
 \end{aligned}
\end{equation}
The maximum is inside the sum because \eqref{eq:center} takes
a supremum over intervals. The last inequality follows from
\((100k^2+3)\log L=o(Z)\). The same \(B\) works for both signs.

\section{A growing-dimensional sieve}\label{sec:sieve}
We use Maynard's multidimensional Selberg sieve \cite[Sections~6--9]{May}.
To see the scale of the input, take \(x=\lfloor X/20\rfloor\).
Then \(\A\subset[x,2x)\). The integer distribution error is at
most one per modulus, and the count in a class is at most \(M/q+1\).
Together with \eqref{eq:E} these verify the three parts of
\cite[Hypothesis~1]{May} up to \(x^\theta\). The coefficients,
\(B\) and the dimension meet the size requirements with Maynard's
\(\alpha=1/10\). Since \(\varphi(16)/16=1/2\),
\[
 \frac{\varphi(B)}{Bk}\sum_{i\le k}\frac{P_i}{2}
    \ge (1/3+o(1))\frac M{\log x}.
\]
Thus \cite[Theorem~3.1]{May} applies with density parameter \(1/4\)
for large \(X\), also to the first \(s=\lfloor k^{1/6}\rfloor\)
forms. It gives a lower bound of order \(\log s\) for the number of hits,
with an unspecified constant depending on \(\theta\). For the explicit
coefficient in \eqref{eq:hits} we prove the sieve estimate directly.

\subsection{Support and pre-sieving}
Use the first \(s=\lfloor k^{1/6}\rfloor\) forms, retaining the
interval \(\A\) of \eqref{eq:forms}. Put
\begin{equation}\label{eq:sieveparameters}
 w=L^{1/4},\quad W=\prod_{\substack{p\le w\\p\nmid B}}p,\quad
 D_0=WB,\quad R=x^{\theta/3},\quad A_0=\frac{\varphi(D_0)}{D_0}.
\end{equation}
Then \(W\le\exp(O(w))\), \(WR^2\le x^\theta\) and \(R^4=o(M)\)
eventually for each fixed \(\Delta>0\). For \(p\nmid D_0\)
we have \(p>w>16h_k\), so the \(s\) roots are distinct modulo \(p\).
Let \(\Omega\) be the number of classes modulo \(W\) in which all
\(s\) forms are coprime to \(W\). Admissibility gives
\begin{equation}\label{eq:omega}
 \frac{\Omega}W\ge\prod_{p\le 2s}\frac1p
             \prod_{2s<p\le w}(1-s/p)\ge\exp(-O(s\log L)).
\end{equation}

For a tuple \(\mathbf d=(d_1,\dots,d_s)\) write \(d=\prod d_i\).
All divisor tuples have squarefree product coprime to \(D_0\).
Each prime in \(d\) has a unique index. Divisibility is coordinatewise.
Let
\[
 F_s(d)=\prod_{p\mid d}(p-s),\qquad U=s^{-1/2},\qquad \tau_s=s\log s,
\]
\[
 u(n)=\frac{\log n}{\log R},\qquad
 f(t)=\frac{\one_{[0,U]}(t)}{1+\tau_s t}\quad(t\ge0).
\]
Use the weights
\begin{equation}\label{eq:lambda}
\begin{aligned}
 y_{\mathbf r}&=\one_{r\le R}\prod_{i=1}^s f(u(r_i)),\qquad
 \lambda_{\mathbf d}=\mu(d)d
             \sum_{\mathbf d\mid\mathbf r}\frac{y_{\mathbf r}}{F_s(r)},\\
 w_n&=\one_{(W,\prod_{i\le s}L_i(n))=1}
    \left(\sum_{\substack{\mathbf d\\d_i\mid L_i(n)\ \forall i}}
                           \lambda_{\mathbf d}\right)^2 .
\end{aligned}
\end{equation}
Coefficients outside the allowed support are zero. Unrestricted
summation over extra prime factors and the prime reciprocal sum give
\begin{equation}\label{eq:maxlambda}
 |\lambda_{\mathbf d}|\le\frac d{F_s(d)}
        \prod_{w<p\le R}\left(1+\frac{s}{p-s}\right)
           \le\exp(O(s\log L)).
\end{equation}

\subsection{The two main forms}
Call two tuples compatible if every common prime has the same
index in both. Write \(\ell=[d,e]\) for the least common multiple
of their products. Define
\[
 Q_0=\sum_{\rm compatible}
       \frac{\lambda_{\mathbf d}\lambda_{\mathbf e}}{\ell},
 \qquad
 Q_m=\sum_{\substack{\rm compatible\\d_m=e_m=1}}
       \frac{\lambda_{\mathbf d}\lambda_{\mathbf e}}{\varphi(\ell)}
          \quad(1\le m\le s).
\]
Here and below \(m\) is a target index.

\begin{lemma}\label{lem:sieveerr}
Uniformly in \(m\) and either sign,
\begin{align}
 S_0:=\sum_{n\in\A}w_n
   &=M\frac{\Omega}W Q_0+O_\Delta(M e^{-c_1Z}),\label{eq:S0}\\
 S_m:=\sum_{n\in\A}w_n\one_{\PP_\sigma}(L_m(n))
   &=P_m\frac{\Omega}{\Phi(W)}Q_m+O_\Delta(M e^{-c_1Z}),\label{eq:Sm}\\
 \sum_{n\in\A}w_n^2&\le M\exp(O(s\log L)).\label{eq:sq}
\end{align}
\end{lemma}
\begin{proof}
Incompatible tuples have no common solution. A compatible pair
gives a unique class modulo \(W\ell\) per allowed class modulo \(W\).
If \(L_m(n)\) is prime, it exceeds \(R\), forcing \(d_m=e_m=1\).
All remaining roots are distinct from the target root at primes
of \(\ell\), hence the class is admissible for \(L_m\).
Since \((\ell,2W)=1\) we have
\(\Phi(W\ell)=\Phi(W)\varphi(\ell)\). These facts give both main terms.

At a fixed squarefree \(\ell\le R^2\) the multiplicity is at most
\((3s)^{\omega(\ell)}\). Each prime chooses an index and a nonempty
subset of the two tuples. For \(a\ge1\),
\[
 \sum_{\ell\le R^4}\frac{\mu^2(\ell)a^{\omega(\ell)}}{\ell}
 \le\prod_{p\le R^4}(1+a/p)\le\exp(O(a\log L)).
\]
The integer error per class is at most one, so the error in
\eqref{eq:S0} is \(\ll WR^2\exp(O(s\log L))\). For the prime
error put \(\mathcal D_0=\{\ell\le R^2:(\ell,D_0)=1\}\), so
\(W\ell\le Q\) and \((W\ell,B)=1\).
The elementary class size bounds and \(1/\Phi(q)\ll L/q\)
give \(E(q)\ll ML/q\) for \(q\le Q\). Therefore
\begin{align*}
 &\sum_{\ell\in\mathcal D_0}\mu^2(\ell)(3s)^{\omega(\ell)}E(W\ell)\\
 &\quad\le
 \left(\sum_{\ell\in\mathcal D_0} E(W\ell)\right)^{1/2}
 \left(\sum_{\ell\in\mathcal D_0}
   \mu^2(\ell)(3s)^{2\omega(\ell)}E(W\ell)\right)^{1/2}\\
 &\quad\ll_\Delta M\exp\big(-c_1 Z/2+O(s^2\log L)\big).
\end{align*}
Both factors retain \((\ell,D_0)=1\). We used \eqref{eq:E} in
the first. Multiplying by \(\Omega\) and the square of
\eqref{eq:maxlambda} is harmless because \(w+s^2\log L=o(Z)\).

For \eqref{eq:sq}, expand four coefficients and bound their absolute
values after imposing compatibility. One prime can now occur
in any nonempty subset of four tuples with a single index, giving
at most \(15s\) choices. Ignoring the \(W\) condition, the one
class modulo their least common multiple \(\ell\le R^4\) contains
at most \(M/\ell+1\le2M/\ell\) integers. Use the preceding Euler
product with \(a=15s\) and \eqref{eq:maxlambda}.
\end{proof}

\subsection{A change of basis at the target index}
On expanding \(Q_0\) in the \(y\) variables, a prime occurring on
only one side gives \(1-p/p=0\). For a common prime with indices
\(i,j\) the four possibilities give \(1-1-1+p\one_{i=j}\).
Thus only equal products \(r\) pair. The matrix on their possible
index assignments is the tensor product over \(p\mid r\) of
\(pI_s-\mathbf1\mathbf1^{\mathsf T}\), divided by \(F_s(r)^2\).
Its local eigenvalues before division are \(p-s,p\). In particular
\begin{equation}\label{eq:q0up}
 Q_0\le\sum_{\mathbf r} y_{\mathbf r}^2\,r/F_s(r)^2.
\end{equation}

For \(Q_m\) use tuples \(\mathbf t\) with \(t_m=1\) and define
\begin{equation}\label{eq:z}
 z_{\mathbf t}=\frac{t}{\varphi(t)}
  \sum_{\substack{\mathbf a\\(a,t)=1}}
       \frac{y_{\mathbf t\mathbf a}}{F_s(a)}
           \prod_{\substack{p\mid a\\ p\nmid a_m}}\frac{-1}{p-1}.
\end{equation}
The tuple \(\mathbf a\) may use all \(s\) indices. Products of tuples
are taken coordinatewise. For \(d_m=1\) the exact relation is
\begin{equation}\label{eq:change}
 \lambda_{\mathbf d}=\mu(d)\varphi(d)
   \sum_{\substack{\mathbf d\mid\mathbf t\\t_m=1}}
                  \frac{z_{\mathbf t}}{F_s(t)}.
\end{equation}
Fix a multiple \(\mathbf r\) of \(\mathbf d\) and compare its
coefficient. A prime of \(d\) is forced into \(t\) and contributes
\(p/(p-1)\), turning \(\varphi(d)\) into \(d\). An additional
prime at index \(m\) must go into \(a_m\). For every other
additional prime the two choices sum to \(p/(p-1)-1/(p-1)=1\).
This proves the identity with the total cutoff still present.

Inserting \eqref{eq:change} into \(Q_m\) cancels primes occurring
on only one side as before. The local matrices on \(s-1\)
indices are now \((p-1)I_{s-1}-\mathbf1\mathbf1^{\mathsf T}\),
with least eigenvalue \(p-s>0\). Consequently
\begin{equation}\label{eq:qmlo}
 Q_m\ge\sum_{\mathbf t:\,t_m=1} z_{\mathbf t}^2/F_s(t).
\end{equation}
Put \(g(n)=\one_{(n,D_0)=1}\mu^2(n)/\varphi(n)\), and let
\(\mathbf e_m(b)\) have coordinate \(b\) at \(m\) and ones elsewhere.
For fixed \(\mathbf t\) and \(b=a_m\), adding further indices in
\eqref{eq:z} can only decrease the nonnegative \(y\). The sum of
absolute values of terms with additional primes is at most the
term with only \(b\), multiplied by
\[
 \prod_{p>w}\left(1+\frac{s-1}{(p-s)(p-1)}\right)-1
      \ll s/w=o(1).
\]
If the base term is zero, all its extensions vanish. Since
\(1/F_s(b)\ge g(b)\) on the support and \(t/\varphi(t)\ge1\),
\begin{equation}\label{eq:zpositive}
 z_{\mathbf t}\ge(1-O(s/w))\sum_{(b,t)=1}
                    g(b)y_{\mathbf t\mathbf e_m(b)}\ge0 .
\end{equation}
This justifies squaring the lower bound despite the negative factors
in \eqref{eq:z}.

\section{The common cutoff and the count of intervals}\label{sec:count}
\subsection{One coordinate}
Uniformly for \(v\ge1\) we claim
\begin{equation}\label{eq:mass}
 \sum_{n\le v}g(n)=A_0\log v+O((\log w)^2),
 \qquad A_0\gg1/\log w .
\end{equation}
Write \(g=b_* * (n\mapsto1/n)\). At \(p\mid D_0\) the only
nonzero coefficient of positive degree of \(b_*\) is
\(b_*(p)=-1/p\), and elsewhere
\(b_*(p)=-b_*(p^2)=1/(p(p-1))\) with higher terms zero.
Hence \(\sum b_*(d)=A_0\). Mertens' estimates give
\[
 \sum |b_*(d)|\ll\log w,\qquad
 \sum |b_*(d)|\log d\ll(\log w)^2 .
\]
For the second bound use \(\sum_{p\le w}(\log p)/p\ll\log w\)
in the differentiated absolute product. There is at most one
additional prime \(B>w\), with bounded \((\log B)/B\).
Convolution with the harmonic sum and the inequality
\(\log v\le\log d\) in the tail now give \eqref{eq:mass}, including
its uniformity in \(B\).

Let \(Z_j=\sum_n g(n)f(u(n))^j\) and
\(\nu_j(n)=g(n)f(u(n))^j/Z_j\) for \(j=1,2\).
Here \(\nu_j\) denotes a probability measure. By partial summation
in \eqref{eq:mass}, the sums against \(f,f^2,tf^2\) are their
integrals on \([0,U]\) multiplied by \(A_0\log R\), with absolute
error \(O((\log w)^2)\) since the total variations are bounded.
Thus
\begin{align}
 Z_2&\sim \frac{A_0\log R}{\tau_s},\qquad
 Z_1\sim\frac{A_0\log R}{\tau_s}\log(1+\tau_s U),\nonumber\\
 \frac{Z_1^2}{Z_2}&\sim A_0\log R\,\frac{\log s}{4s},
 \qquad s\,\av_{\nu_2}u\longrightarrow\frac12.\label{eq:zratio}
\end{align}
Indeed \(\log(1+\tau_s U)\sim(\log s)/2\) and
\[
 \int_0^U\frac{t\dd t}{(1+\tau_s t)^2}
   =\frac{\log(1+\tau_s U)+(1+\tau_s U)^{-1}-1}{\tau_s^2}.
\]
The additive error in the scaled expectation from partial
summation is \(O_\theta(s\tau_s\log^3 L/L)=o(1)\).
We will keep \(Z_2^s\) exactly, using \eqref{eq:zratio} only for
a ratio in which the growing power cancels.

\subsection{The common support of two copies}
For squarefree \(a\) coprime to \(D_0\), monotonicity gives
\begin{equation}\label{eq:divprob}
 \Pr_{\nu_j}(a\mid n)\le 1/\varphi(a).
\end{equation}
To see this, put \(n=ab\), note that only \((a,b)=1\)
contributes, bound \(f(u(ab))\) by \(f(u(b))\) and extend the
\(b\) sum. Two independent samples from either measure therefore
share a prime with probability \(O(\sum_{p>w}(p-1)^{-2})=O(1/w)\).

Take \(s-1\) independent samples from \(\nu_2\). By Markov's
inequality and \eqref{eq:zratio}, the probability that the sum
of their \(u\) values is at most \(1-U\) is at least \(1/3\)
for large \(X\). Add two independent \(\nu_1\) samples. Each has
\(u\le U\), so each separately completes the \emph{same} first
\(s-1\) coordinates to a tuple satisfying the total cutoff.
The event that any two of the \(s+1\) samples share a prime
has probability \(O(s^2/w)=o(1)\). Discard it even for the two
target samples. On the remaining event the terms occur in the
square of \eqref{eq:zpositive}, and \(1/F_s(t)\ge g(t)\).
Consequently \eqref{eq:qmlo} gives
\begin{equation}\label{eq:qmbound}
 Q_m\ge(1/3-o(1))Z_2^{s-1}Z_1^2 .
\end{equation}

For \eqref{eq:q0up}, the local factor relative to \(g(r)\) is
\(p(p-1)/(p-s)^2\le1+Cs/p\) at \(p\mid r\), for an absolute
constant \(C\). Bound the summand on its support by the product
of the corresponding one-coordinate factors, then drop the total
cutoff and the mutual coprimality restrictions. Expanding the
product in one coordinate and using \eqref{eq:divprob} bounds
its mean multiplier by
\(\prod_{p>w}(1+Cs/(p(p-1)))\le\exp(O(s/w))\).
Thus
\begin{equation}\label{eq:q0bound}
 Q_0\le Z_2^s\exp(O(s^2/w))=(1+o(1)) Z_2^s .
\end{equation}

\subsection{The even factor and the number of starting points}
\begin{proof}[Proof of Theorem~\ref{th:cluster}]
Put \(M_0=M(\Omega/W)Z_2^s\). Since \(Z_2\ge1\), \eqref{eq:omega}
shows that the errors in \eqref{eq:S0} and \eqref{eq:Sm} are
\(o(M_0/s)\). We have \(2\mid W\) and \((W,B)=1\). Therefore
\begin{equation}\label{eq:even}
 \frac W{\Phi(W)} A_0
   =\frac{\varphi(W)}{\Phi(W)}\frac{\varphi(B)}{B}
   =\frac12\frac{\varphi(B)}B\ge\frac13.
\end{equation}
Together with \(P_m/M\sim1/L\), \(\log R/L\sim\theta/3\),
\eqref{eq:zratio}, \eqref{eq:qmbound} and \eqref{eq:q0bound},
this gives
\begin{align*}
 S_0&\le(1+o(1))M_0,\\
 \sum_{m=1}^s S_m
 &\ge(1/3-o(1))\,M_0\frac{s}{L}\frac{W}{\Phi(W)}
                      \frac{Z_1^2}{Z_2}\\
 &\ge(1/108-o(1))\,\theta M_0\log s .
\end{align*}
The factors in \(1/108\) come from the cutoff probability,
\eqref{eq:even}, the integral ratio and the choice of \(R\).

Let \(G_\sigma\) be the set of \(n\in\A\) for which at least
\(\theta(\log s)/300\) of the first \(s\) forms hit \(\PP_\sigma\).
The other \(n\)'s contribute at most \(\theta(\log s)S_0/300\)
to the second sum. Since \(1/108-1/300=4/675>0\),
\(s\sum_{n\in G_\sigma} w_n\gg\theta M_0\log s\). Cauchy's
inequality, \eqref{eq:sq} and \eqref{eq:omega} imply
\[
 \#G_\sigma\gg
 \frac{(\theta M_0\log s)^2}{s^2 M\exp(O(s\log L))}
 \ge M\exp(-O_\Delta(s\log L)).
\]
As \(s=\lfloor k^{1/6}\rfloor\), eventually
\(\log s\ge(\log L)/121\). The threshold exceeds
\(\theta\log L/40000=\Delta^2\log L/400000\).

Take the closed interval \([L_1(n),L_k(n)]\) at each such starting
point. Its length is \(16d_h\le32 k\log k\le L^{1/3}\) for all
large \(X\). Two intervals intersect exactly when their starting
indices differ by at most \(d_h\). Choose intervals alternately
from \(G_+\) and \(G_-\), removing from each set all indices that
meet the latest interval. A step deletes at most \(2d_h+1\)
indices from each set. If \(N_*=\min(\#G_+,\#G_-)\), this gives
at least \(\lfloor N_* /(4d_h+2)\rfloor\) choices for each sign,
even if the sets coincide. Absorbing the polynomial loss in
\eqref{eq:count} finishes the proof.
\end{proof}

\begin{remark}
For the slope \(16\), the quantity \(\varphi_{L_m}(W)\) of
\cite{May} equals \(\Phi(W)\). When using the local factors of
that paper it is important to keep \(\varphi(W)/\Phi(W)=1/2\)
from the allowed classes in (9.38). The product restricted to
primes dividing the slope outside \(WB\) would be empty here.
Equation \eqref{eq:even} was obtained directly from those classes,
independently of any local product convention.
\end{remark}

\appendix
\section{An exact check at a composite ideal modulus}\label{sec:audit}
This calculation tests the integrated moment of Lemma~\ref{lem:moment}
with two orientations at a split prime and nonunits at an even
exponent. Take \(X=2^{72}\), \(\Delta=1/96\) and \(J=(X,X+2^{59}]\),
so \(H=2^{59.25}\). Use
\[
 z_1=(98251,415),\qquad z_2=(98251,47),\qquad w=(699457,2).
\]
These are primitive canonical generators. The short coordinates
agree modulo \(16\). Their norms and the long norm are
\[
 l_1=9652914551,\quad l_2=9653254583,\quad m=489240094841 .
\]
The prime factors of \(l_1\) are \(7,17,23,97,103,353\),
and those of \(l_2\) are \(7,23,199,503,599\).
The long norm is prime and the two short Möbius coefficients are
\(+1,-1\). Both products are primitive, with norms congruent to
\(15\bmod16\). Their distances from the left endpoint are
\[
 ml_1-X=226347553663717695,\quad
 ml_2-X=392704841592692607 .
\]
These give two records of the last term in \eqref{eq:vaughan}.

A local test block may be taken with \(N=2^{33}\), \(M=2^{38}\).
The actual dyadic grid starting at \(R_0=2^{13.5}\) places the
same records in blocks with lower endpoints \(2^{32.5}\) and
\(2^{38.5}\), respectively. Both choices have
\(2<N^{1/24}<3\), hence \(\V=\{0,1,2\}^2\).
In \((\bar z_1\bar z_2)\) the two primes above \(7\) correspond
to roots \(3,4\) of \(u^2=2\bmod7\). The prime corresponding
to the root \(18\bmod23\) occurs twice. Thus
\[
 Q=93182041628748137233,\qquad D=Q/23^2=176147526708408577
\]
and \(49\mid D\). For the complex sum \(S_b(\theta)\) in the definition of
\(F_V\), write \(I_{28}=\sum_{b\bmod\fq}\int_{\T^3}|S_b(\theta)|^{28}\dd\theta\).
With probability Haar measure we find
\begin{equation}\label{eq:integral}
 I_{28}=6152883366672143998756278922883994147768 .
\end{equation}
Assigning value one also to nonunits at the repeated prime above
\(23\) would give \(8970796653979502710712386077116449257240\).

Order the shifts lexicographically and let \(d\) be the difference
of the occupation vectors of the two ordered 14-tuples. With last
five entries \(x,y,z,a,b\), the zero total sum and \eqref{eq:ortho}
give the first four entries
\[
 \begin{aligned}
 d_0&=x+y+\frac{3z+5a+5b}{2}, &d_1&=-x-z-2a-b,\\
 d_2&=-y+\frac{z+a-b}{2}, &d_3&=-x-y-2(z+a+b).
 \end{aligned}
\]
Keep integral vectors with \(\|d\|_1\le28\).
For the exact nonempty union of supports \(S\supseteq\operatorname{supp}d\)
put \(k'=14-\|d\|_1/2\). The ordered multiplicity is
\[
 (14!)^2[T^{k'}]\prod_{i\in S}
       \sum_{j\ge\one_{d_i=0}}\frac{T^j}{j!\,(j+|d_i|)!}.
\]
Indeed, \(j\) counts copies common to the two sides at that position.
The union of supports determines the zero factors, and \(d\bmod2\)
determines the sign factors in each residue field. Include the lift
multiplicity at each prime power. The accompanying code also
compares the full set of differences with the set obtained by
joining equal frequencies. Base \(29\) is injective on difference
vectors with entries between \(-14\) and \(14\).

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Object counted & Cardinality\\
\midrule
Half-tuple occupation vectors & \(319770\)\\
Frequencies & \(8394\)\\
Ordered occupation pairs at equal frequency & \(35671470\)\\
Distinct difference vectors & \(42927\)\\
Pairs \((d,S)\) of positive multiplicity & \(100267\)\\
Union and parity classes & \(1318\)\\
Ordered tuples satisfying \eqref{eq:ortho} & \(626132574078865678371849\)\\
\bottomrule
\end{tabular}
\end{center}
The full nine-point box gives
\mbox{\(\sum_{b\bmod\fq} F_V(b)^{28}\le 8394\,I_{28}\)}, with \(I_{28}\)
as in \eqref{eq:integral}. This upper bound counts all frequencies
before local zeros restrict the support for each \(b\).
Neither theorem uses these numerical checks.

\section*{Preparation and review status}
\addcontentsline{toc}{section}{Preparation and review status}
Rui Hao is the sole named human contributor and submitter. He directed the investigation and discussed the principal results. The mathematical development, manuscript drafting, internal review and computational checks were primarily performed using OpenAI ChatGPT and Codex. The human contributor confirms partial understanding of the proof; the whole proof has not been independently checked and understood by a human. The manuscript is offered for independent mathematical scrutiny. The internal AI and computational checks do not constitute external peer review or establish priority.

\end{document}